\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=155mm,top=26mm,bottom=25mm,headheight=15pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath,booktabs,array,microtype,fancyhdr,tikz,needspace,titlesec,caption}
\usepackage{enumitem}
\definecolor{sea}{HTML}{02685E}
\definecolor{ink}{HTML}{192F49}
\definecolor{pale}{HTML}{E8F3F1}
\definecolor{rust}{HTML}{884320}
\definecolor{soft}{HTML}{E9EFF6}
\usepackage[unicode,colorlinks,urlcolor=sea,linkcolor=sea,citecolor=sea,bookmarksopen=true,bookmarksopenlevel=1,
pdfauthor={OpenAI GPT-6.3 Astra (Codex, max)},
pdftitle={Negative definite three-leg Seifert plumbings determine the Weil representation of normalized SU(2) end defects without expanding \^Z},
pdfsubject={3d modularity, false theta series and integral defect lattices}]{hyperref}
\usepackage{bookmark}
\usepackage{accsupp}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\titleformat{\section}{\Large\bfseries\color{ink}}{\color{sea}\thesection}{.7em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\color{sea}\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .3ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .5ex minus .3ex}{.65ex}
\setlist{leftmargin=1.85em,itemsep=.25ex,topsep=.55ex,parsep=.15ex}
\allowdisplaybreaks[1]
\newcommand{\subh}[1]{\par\addvspace{.55ex}\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\link}[2]{\hyperref[#1]{#2}}
\newcommand{\scn}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\thm}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\prp}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\newcommand{\fig}[1]{\hyperref[#1]{Figure~\ref*{#1}}}
\newcommand{\eqn}[1]{\hyperref[#1]{\textup{(\ref*{#1})}}}
\newcommand{\head}[2]{\section{#2}\label{#1}}
\newcommand{\parthead}[2]{\subsection{#2}\label{#1}}
\newtheoremstyle{result}{7pt plus 2pt minus 1pt}{6pt plus 2pt minus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\Om}{\Omega_m}
\newcommand{\odd}{P^-}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\C}{\mathbb C}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\B}{\mathbb Z[1/2]}
\begin{document}
\thispagestyle{first}
\phantomsection\label{top}
\begin{center}
{\fontsize{19}{22}\selectfont\bfseries\color{ink}
Negative definite three-leg Seifert plumbings\\
determine the Weil representation of normalized\\
$\mathrm{SU}(2)$ end defects without expanding \BeginAccSupp{method=hex,unicode,ActualText=1E90}$\widehat Z$\EndAccSupp{}\par}
\vspace{8pt}
{\normalsize OpenAI GPT-6.3 Astra (Codex, reasoning effort max)\par}
\vspace{2pt}
{\small 14 December 2026\quad $\cdot$\quad AI-generated research, without independent human review\par}
\end{center}
\begin{abstract}
For a negative definite Seifert star with three legs we compute the Weil subspace generated by all $\mathrm{SU}(2)$ terminal defects, after removing each integral's monomial factor and finite terms. Its coefficient space is the odd image of an explicit sum of eight divisor matrices. We construct linear combinations of defects realizing every component. In two families of equal level we determine the row lattices over $\Z[1/2]$. At level $18$ they have ranks four and five. At level $450$ one has rank $100$, strictly between the full sign space and its primitive part. At odd primes the odd Gram rank can fall to one with unbounded defect rank. The projector also gives a quantum Jacobi form and a pole obstruction for harmonic Maass lifts.
\end{abstract}
\head{sec:question}{Determining the representation}
Can one recover the Weil representation of a three-fibre Seifert manifold without first computing its $\widehat Z$ series? Cheng, Coman, Kucharski, Passaro and Sgroi identify individual components for Brieskorn spheres and pose this problem for general stars \cite[Theorem 1 and \S5.1, pp.~21, 35]{cheng}.

Here $\widehat Z_b$ denotes the homological block, the $q$-series attached to a plumbing and a label $b$ by the contour integral of Gukov, Pei, Putrov and Vafa \cite[(3.145)--(3.146)]{gppv}. Cheng, Chun, Ferrari, Gukov and Harrison relate such series to subrepresentations of the Weil representation \cite[\S3.3, (3.33)--(3.36), p.~66]{orig}. We compute the space generated by the individually normalized end defects of \cite[Definition 1]{cheng}. Counting pairs of terms with the same label reduces each of eight sign patterns to two divisibility tests.

Consider the two stars
\[
  Y_1=M(-1;1/2,1/3,1/9),\qquad Y_2=M(-2;1/2,1/3,2/3).
\]
The first two entries of \cite[Table~2]{cheng} give both stars the primitive space $18+9$. Their normalized spaces differ by one old line. In the notation of \cite[(1.6)]{cheng}
\begin{equation}\label{false}
 F_{m,r}(\tau)=\sum_{n\equiv r\ (2m)}\sgn(n)\,q^{n^2/(4m)},\qquad
 q=e^{2\pi i\tau},\quad \Im\tau>0,\quad \sgn(0)=0,
\end{equation}
the second star contains the line
\begin{equation}\label{extra}
 F_{18,3}+F_{18,15}-F_{18,9}=F_{2,1}.
\end{equation}
The first star is orthogonal to that line in coefficient space. To see the equality in \eqn{extra}, observe that $3,15,27$ reduce after division by three to the three lifts of $1\bmod4$, and $F_{18,27}=-F_{18,9}$. We prove the distinction in a family, then exhibit the line using two integrals in \scn{sec:tests}.
\parthead{sec:statement}{The normalized space}
Write $Y=M(a;q_1/p_1,q_2/p_2,q_3/p_3)$, where $a\in\Z$, $0<q_i<p_i$ and $\gcd(q_i,p_i)=1$. Set
\begin{equation}\label{level}
 e=-a-\sum_i q_i/p_i>0,\quad P=\lcm(p_1,p_2,p_3),\quad d=Pe,\quad m=Pd.
\end{equation}
Here $d$ is integral since every $p_i$ divides $P$. Use the negative continued fractions of $p_i/q_i$. We take the $\mathrm{SU}(2)$ integral of \cite[Definition 1]{cheng}, all degree-parity labels, and arbitrary nonnegative highest weights $\nu_i$ at the three terminal vertices. A zero weight means that no defect is inserted there.

For each choice, remove the common scalar and the common power of $q$ specified in \eqn{normalization} below. Identify series whose difference has finite support in rational exponents. Only then take the complex linear span, denoted by $\mathcal V(Y)$. This order lets a term with arbitrarily large highest weight be compared with a term of small weight.

Let $V_m=\C^{\Z/(2m)}$ with its usual inner product. Write $[A]$ for the indicator of an assertion. Following \cite[(2.40)--(2.42)]{cheng}, set
\begin{equation}\label{omega}
 \Om(v)_{rs}=[2v\mid r+s]\,[2m/v\mid r-s]\quad(v\mid m),\qquad
 \odd=\tfrac12(I-\Om(m)).
\end{equation}
Here $\Om(m)$ sends $r$ to $-r$. Define $\mathcal F_m$ on $V_m$ by
$\mathcal F_m(c)=\sum_r c_r F_{m,r}$. It kills the even part. For odd $c$, the coefficient of $q^{n^2/(4m)}$ for $n>0$ is $2c_{n\bmod 2m}$. Every residue occurs infinitely often, so this identification is injective even modulo finite terms.

\begin{theorem}[Gram formula]\label{main}
For $J\subseteq\{1,2,3\}$ put $u_J=\lcm_{j\in J}p_j$ and $w_J=(\prod_{j\in J}p_j)/u_J$, with both empty values equal to one. Then
\begin{equation}\label{eight}
 \boxed{\displaystyle
 G_Y=\sum_{J\subseteq\{1,2,3\}}(-1)^{3-|J|}w_J\,\Om(P/u_J),
 \qquad \mathcal V(Y)=\mathcal F_m\big(\im(\odd G_Y)\big).}
\end{equation}
The matrix $G_Y$ is positive semidefinite and commutes with the Weil action. With one row for each individual coset and each $1\le 1+\nu_i\le2p_i$, the integer coefficient matrix $D$ of \eqn{rows} satisfies $D^tD=32G_Y$.
\end{theorem}

The eight summands correspond to the possible sets of legs on which two sign choices agree. Matching their cosets imposes one congruence on the difference of two residues. Counting the lifts gives a second congruence on their sum. Together they are precisely the two indicators in \eqn{omega}. The numerators $q_i$ enter the resulting operator only through $d$. They still matter for finding an individual label.
\subh{Scope of the result.}
There are three separate questions. The first is to compute the normalized space. \thm{main} does so without expanding any series, and \thm{sectors} gives a divisor test for its dimension. The second asks whether the result always has one of the two proposed forms in \cite[(2.48)]{cheng}. The \link{selective}{level-$450$ example} rules out that stronger equality. The third uses a single shift for an entire linear combination of raw integrals. The \link{raw}{shift argument} below treats exactly that quantifier.
We describe the finite Weil action on coefficients. Section~\ref{sec:consequences} applies that action to the quantum Jacobi question and to the poles of candidate mock forms.

\head{sec:proof}{From the integral to the Gram matrix}
\parthead{sec:end}{One label and one weight}
Let $M$ be the plumbing matrix. Its central entry is $a$, two adjacent vertices have entry one, and the $i$th leg has block $-L_i$. The diagonal entries of $L_i$ are the partial quotients of $p_i/q_i$ in the negative continued fraction, and its neighbouring entries are $-1$. Write $t_i$ for the last vertex of this leg, using local indices for entries of $L_i$.

The determinant recursion along a leg gives
\[
 \det L_i=p_i,\qquad (L_i^{-1})_{11}=q_i/p_i,\qquad
 (L_i^{-1})_{1t_i}=1/p_i.
\]
Indeed the determinants of consecutive trailing submatrices have ratio equal to the corresponding continued fraction, starting with the empty determinant one. The corner cofactor is one. The central Schur complement is $-e$, so $M$ is negative definite and $|\det M|=e\prod_i p_i$.

Use $\delta_v=\deg(v)\bmod 2$ and let $b$ run through $(\delta+2\Z^{|V|})/2M\Z^{|V|}$. Extend the three weights by zero to the other vertices, obtaining a vector $\nu$. Write $0$ for the central vertex. The prefactor sign in \cite[Definition 1]{cheng} is positive here because $M$ has no positive eigenvalues. On the single coset $b+\nu+2M\Z^{|V|}$, Definition 1 and (1.3) of \cite{cheng} specialize to
\begin{equation}\label{integral}
 q^\kappa\,\operatorname{CT}_{\rm pv}\!
 \left[
 \frac{\prod_i(z_{t_i}^{A_i}-z_{t_i}^{-A_i})}{z_0-z_0^{-1}}
 \sum_{l\in b+\nu+2M\Z^{|V|}}q^{-l^tM^{-1}l/4}\prod_v z_v^{l_v}
 \right],
\end{equation}
where $A_i=1+\nu_i$ and $\kappa=(3\,\mathrm{signature}(M)-\tr M)/4$. At each end the factor $z-z^{-1}$ cancels the denominator of the character \cite[(2.5)]{cheng} $(z^{A_i}-z^{-A_i})/(z-z^{-1})$. All bivalent vertices force $l_v=0$. Each end sets $l_{t_i}=\epsilon_i A_i$ with coefficient $-\epsilon_i$. At the centre, averaging the Laurent expansions at zero and infinity gives $\sgn(l_0)/2$ for the odd index $l_0=2k+1$.

\begin{figure}[htb]\centering
\begin{tikzpicture}[x=1.03cm,y=.72cm,>=stealth,font=\small]
\node[circle,fill=ink,text=white,inner sep=4pt](c)at(0,0){$a$};
\node[left] at(-.44,0){$2k+1$};
\foreach \y/\i in {1.38/1,0/2,-1.38/3}{
\node at (2.65,\y) (arm\i) [draw=sea,rounded corners=2pt,minimum width=2.9cm,fill=pale,inner sep=4pt]{$-L_{\i}$};
\node at (5.0,\y) (end\i) [circle,draw=ink,inner sep=2pt]{$t_{\i}$};
\draw[ink,thick](c)--(arm\i)--(end\i);
\node[anchor=west] at(5.42,\y){$\epsilon_{\i}A_{\i}$};
\draw[->,sea](6.85,\y)--(7.84,\y);
\node[anchor=west] at(8.05,\y){$(P/p_{\i})\,\epsilon_{\i}A_{\i}$};}
\end{tikzpicture}
\caption{Contribution of each leg to the residue in \eqn{square}. Each box denotes a whole leg including its marked end. The central contribution is $P(2k+1)$.}\label{fig:star}
\end{figure}

Complete the square using the same Schur complement. With the integer $R$ indicated in \fig{fig:star},
\begin{equation}\label{square}
 R=P(2k+1)+\sum_i(P/p_i)\epsilon_i A_i,\qquad
 -\frac{l^t M^{-1}l}{4}
 =\frac{R^2}{4m}+\frac14\sum_i(L_i^{-1})_{t_it_i}A_i^2 .
\end{equation}
Indeed the central square before dividing by $4e$ is $(2k+1+\sum_i \epsilon_i A_i/p_i)^2$. The scalar and power removed from the single-coset integral are therefore
\begin{equation}\label{normalization}
 -\tfrac12\,q^{\,\kappa+\frac14\sum_i(L_i^{-1})_{t_it_i}A_i^2}.
\end{equation}
The residual coefficient is $\sgn(2k+1)\prod_i\epsilon_i$. Changing $\sgn(2k+1)$ to $\sgn R$ affects finitely many $k$ for fixed signs and weights. Even those corrections lie in one translate of the integer exponents, since changing $l$ by $2Mx$ changes $-l^t M^{-1}l/4$ by $-l^tx-x^tMx\in\Z$.

Reversing $l$ gives the same integral on the opposite coset. In the convention that takes the union of the two cosets, divide out a further factor of two when they are distinct. At fixed $\nu$ the other label is $-b-2\nu$. Keeping both labels preserves the span and specifies exactly which multiplicities enter the Gram formula.

\parthead{sec:coset}{The finite row set}
\begin{lemma}[Matching labels]\label{match}
For two choices $(k,\epsilon)$ and $(k',\epsilon')$ at fixed $A$, put $z_i=(\epsilon'_i-\epsilon_i)A_i/2$. They have the same label if and only if an integer $h$ satisfies
\begin{equation}\label{legs}
  q_i h\equiv z_i\pmod{p_i}\quad(1\le i\le3),\qquad
  k'-k=-eh-\sum_i z_i/p_i.
\end{equation}
In that case $R'=R-2dh$.
\end{lemma}
\begin{proof}
Solve $Mx=(l'-l)/2$ with central coordinate $x_0=h$. The leg vectors are $L_i^{-1}(h e_1-z_i e_{t_i})$. The first entry $(q_i h-z_i)/p_i$ is integral precisely under the stated congruence. Integrality then propagates along the leg by its tridiagonal equations, also covering a one-vertex leg. Inserting the first entries into the central equation gives \eqn{legs}. Conversely these entries solve every equation. Substitution in \eqn{square} gives the last identity.
\end{proof}

With signs fixed, $P\mid h$. Thus the exact period of the label in $k$ is $d$, and one period changes $R$ by $2m$. Denote the label of $(A,\epsilon,k)$ by $b(A,\epsilon,k)=l-\nu\bmod 2M\Z^{|V|}$. Define
\begin{equation}\label{rows}
 D_{(A,b),r}=\sum_{\epsilon\in\{\pm1\}^3}\ \sum_{k=0}^{d-1}
 \Big(\prod_i\epsilon_i\Big)\,[b(A,\epsilon,k)=b]\,[R\equiv r\pmod{2m}].
\end{equation}
The normalized tail is $\sum_r D_{(A,b),r}F_{m,r}$. The box $1\le A_i\le 2p_i$ suffices. Increasing $A_i$ by $2p_i$ and replacing $k$ by $k-\epsilon_i$ fixes $R$. The change of $l/2$ is $\epsilon_i(p_i e_{t_i}-e_0)\in M\Z^{|V|}$, by taking $h=0$ in the leg system. The change of $\nu$ relabels $b$ uniformly. This proves periodicity of the entire list of rows, including the zero rows.

\parthead{sec:count}{Counting ordered pairs}
\begin{proof}[Proof of \thm{main}]
Fix the first sign vector in $(D^tD)_{r,s}$ and the subset $J$ of unchanged signs. Put $u=u_J$, $v=P/u$. The sign of this ordered pair is $(-1)^{3-|J|}$. As the weights vary, $x_i=\epsilon_i A_i$ runs once modulo $2p_i$. Equation \eqn{legs} becomes
\[
 h\equiv0\bmod u,\qquad x_i\equiv-q_i h\bmod p_i\quad(i\notin J).
\]
Since $s=r-2dh\bmod 2m$, the class of $h$ modulo $P$ is determined when it exists. Existence with $u\mid h$ amounts to $2du\mid r-s$.

The residue $r$ then fixes $k$ modulo $d$ provided
\begin{equation}\label{fiber}
 \sum_i (P/p_i)x_i\equiv r-P\bmod 2P.
\end{equation}
Each constrained $x_i$ has two lifts and each free one has $2p_i$ choices. Their variations in \eqn{fiber} generate the multiples of $\gcd(P,(P/p_j)_{j\in J})=v$. Indeed a constrained variable contributes step $P$, and a free one step $P/p_j$. Modulo $v$ the fixed contribution is
\[
 -h\sum_{i\notin J}(P/p_i)q_i\equiv dh \pmod v
\]
by \eqn{level}. Hence the second condition is $v\mid r-dh$, or $2v\mid r+s$. Now $k'$ is determined modulo $d$ by \eqn{legs}, whose right side is integral by the leg congruences.

The image of the variation group has $2P/v=2u$ elements. Each soluble fibre therefore has $8\prod_{j\in J}p_j/(2u)=4w_J$ elements. Including the eight first sign vectors gives $32w_J$ times the two indicators of $\Om(v)$, with the indicated sign. This proves $D^tD=32G_Y$. Since $\ker D=\ker D^tD$ over $\C$ for real $D$, the column spaces of $D^t$ and $G_Y$ agree. Applying $\odd$ proves \eqn{eight}.

The commutation with the Weil action is the divisor-matrix identity of Cappelli, Itzykson and Zuber \cite[p.~9, (4) and Proposition 1]{ciz}. With $n=m$ their $\Omega_\delta$ is our $\Om(m/\delta)$. We give the short verification in our convention. It suffices to check the diagonal phase $e^{2\pi i r^2/(4m)}$ and the Fourier matrix $\mathcal S_{rs}=e^{-2\pi i rs/(2m)}/\sqrt{2m}$. The diagonal phase commutes by $4m\mid r^2-s^2$ on the support of $\Om(v)$. That support is the subgroup
\[
  \{(va+(m/v)b,\,va-(m/v)b):a,b\in\Z\}\pmod{2m}.
\]
It has size $2m$, since its column lattice has index $2m$ and contains $2m\Z^2$. The pairing $(rr'-ss')/(2m)$ is integral there. Thus the group equals its annihilator for this perfect pairing modulo one. Conjugation by $\mathcal S$ Fourier-transforms its indicator with factor $1/(2m)$ and fixes it.
\end{proof}

\subh{A prescription for individual defects.}
A target coefficient vector $c$ in the image gives an explicit combination of labels. Solve $\odd G_Y x=c$ on the odd subspace. The weights on the finite list \eqn{rows} are $Dx/32$, since $\odd D^t(Dx/32)=c$. This also works over $\Q$ for rational $c$. The next section gives the inverse on each nonzero eigenspace.
\head{sec:compute}{Which Weil components occur?}
Skoruppa decomposes the cyclic Weil module using signs and orthogonal complements of lifts from lower levels \cite[Theorem 1.8, p.~22]{sko85}, \cite[pp.~23--24, after Lemma 3]{sko07}. We write the simultaneous projectors explicitly to compute \eqn{eight} without forming a $2m$-by-$2m$ matrix. They distinguish stars even at equal level and with the same exact-divisor signs.

\parthead{sec:old}{Signs and lifts}
A divisor $a\mid m$ is exact if $\gcd(a,m/a)=1$. Such divisors form a group $\mathcal A$ under $a*b=ab/\gcd(a,b)^2$. Write $W_a=\Om(a)$. For fixed $r$, the two conditions in \eqn{omega} prescribe a unique $s\bmod 2m$, since the moduli have gcd two. This permutation reverses the sign at each prime power of $a$ and leaves the other signs fixed. At $2^\alpha\Vert m$ the sign acts modulo $2^{\alpha+1}$. Thus $W_aW_b=W_{a*b}$ and $W_m$ is negation.

For $f^2\mid m$ set $k=m/f^2$ and define
\begin{equation}\label{old}
 U_f:V_k\longrightarrow V_m,\qquad
 e_j\longmapsto\sum_{b=0}^{f-1}e_{fj+2mb/f},\qquad
 E_f=\tfrac1f U_f U_f^t=\tfrac1f\Om(f).
\end{equation}
The sums have disjoint supports. For $f^2\mid m$ the two congruences for $\Om(f)$ are equivalent to $f\mid r$ and $s\equiv r\bmod 2m/f$, which proves the last equality. The image consists of vectors supported on multiples of $f$ and constant under translation by $2m/f$. These are the old vectors from level $k$ because $\mathcal F_m U_f=\mathcal F_k$ by putting $n=f l$ in \eqn{false}. In particular $E_f$ is an orthogonal projector. For $f^2,g^2\mid m$, translation by $2m/f$ preserves divisibility by $g$ since $fg\mid m$. The two averages therefore commute and $E_fE_g=E_{\lcm(f,g)}$.

Every $W_a$ preserves these supports and permutes the lifts. On $U_f V_k$ it induces the exact divisor $a_f=\gcd(a,k)$ of $k$, by division of the signed congruences by $f$ and reduction modulo $2k$. For an arbitrary divisor $v\mid m$, put
\[
 f(v)=\gcd(v,m/v),\qquad
 a(v)=\prod_{\substack{p^\alpha\Vert m\\2v_p(v)>\alpha}}p^\alpha .
\]
Then
\begin{equation}\label{factor}
 \Om(v)=f(v)\,E_{f(v)} W_{a(v)}.
\end{equation}
Indeed, writing $f=f(v)$, the congruences force $f\mid r,s$. Dividing them by $f$ leaves the exact divisor $v/f$ at level $m/f^2$. Its prime powers are exactly the surviving factors of $a(v)$. Hence the matrix is $U_f\Omega_{m/f^2}(v/f)U_f^t$, proving the factorization also at a tie $2v_p(v)=\alpha$.

\parthead{sec:sectors}{A scalar formula for the dimension}
For a sign character $\chi:\mathcal A\to\{\pm1\}$ with $\chi(m)=-1$ and $t^2\mid m$, define
\begin{equation}\label{joint}
 L_\chi=\frac1{|\mathcal A|}\sum_{a\in\mathcal A}\chi(a)W_a,\qquad
 Q_t=\sum_{h^2\mid m/t^2}\mu(h)E_{th},\qquad \Pi_{t,\chi}=Q_t L_\chi .
\end{equation}
Here $\mu$ is the M\"obius function. On a simultaneous eigenvector, $t$ records exactly the averages $E_f$ that fix the vector. Some choices of $t$ and $\chi$ are incompatible and give the zero space.

\begin{theorem}[Component test]\label{sectors}
The matrices $\Pi_{t,\chi}$ form a mutually orthogonal decomposition of $\odd$, allowing zero summands. Their dimensions $n_{t,\chi}$ and the scalars $\gamma_{t,\chi}$ of $G_Y$ on their images are
\begin{align}
 n_{t,\chi}
  &=\frac{2}{|\mathcal A|}
    \sum_{h^2\mid m/t^2}\mu(h)
    \prod_{p^\alpha\Vert m}
       \big(\gcd(p^\alpha,m/(th)^2)+\chi(p^\alpha)\big),\label{dimensions}\\
 \gamma_{t,\chi}
  &=\sum_{\substack{J\subseteq\{1,2,3\}\\ f(v_J)\mid t}}
   (-1)^{3-|J|}w_J f(v_J)\chi(a(v_J)),\qquad v_J=P/u_J.\label{eigen}
\end{align}
On nonzero summands $\gamma_{t,\chi}\ge0$. The normalized space has dimension $\sum_{\gamma_{t,\chi}>0}n_{t,\chi}$. Its orthogonal projector is $\Pi=\sum_{\gamma_{t,\chi}>0}\Pi_{t,\chi}$, and the inverse of $G_Y$ on this image is $\sum_{\gamma_{t,\chi}>0}\gamma_{t,\chi}^{-1}\Pi_{t,\chi}$.
\end{theorem}
\begin{proof}
On a joint eigenvector of the $E_f$, the set of indices acting as one contains $1$, is closed under divisors and under lcm. It consists of the divisors of a unique $t$. M\"obius inversion gives $Q_t$ and character orthogonality gives $L_\chi$. Restricting to odd vectors imposes $\chi(m)=-1$. Equations \eqn{factor} and \eqn{eight} now give \eqn{eigen}. Positivity follows from the Gram identity.

To compute the dimension take the trace of $E_f W_a$. On the smaller level $k=m/f^2$ a residue is fixed precisely when it is a multiple of $\gcd(a,k)$, giving $2k/\gcd(a,k)$ fixed residues. Summing this trace with weights $\chi(a)$ amounts, for each $p^\alpha\Vert m$, to choosing between the factor $\gcd(p^\alpha,k)$ and $\chi(p^\alpha)$. Inserting $f=th$ proves \eqn{dimensions}.
\end{proof}

\subh{Recovering the proposed projectors.}
For $K\le\mathcal A$ with $m\notin K$, the projector of \cite[(2.42)]{cheng} keeps the characters trivial on $K$ at all depths. The primitive projector in (2.44) there keeps only $t=1$, since each additional factor is $I-E_f$ for $f>1$, $f^2\mid m$. We exclude $f=1$ throughout that product, as $E_1=I$. Thus equality with either space can be decided by comparing the indicated cells of positive dimension. No assumption of irreducibility of the individual cells is needed.

\head{sec:family}{Equal levels and different defect lattices}
The identity $D^tD=32G_Y$ recovers the row space over $\Q$. In finite characteristic distinct rows can have cancelling contributions to the Gram matrix. We now determine the actual row lattice in two families. We work over $B=\B$ throughout this section, so that taking the odd part is an integral splitting. We use $b$ as a numerical parameter and write $\beta$ for a plumbing label.

\parthead{sec:two}{Two choices of the third leg}
Let $b\ge3$ and $s\ge1$ be odd and coprime. Choose $0<q_2<b$ coprime to $b$. There is a unique $0<q_3<b^2$ with
\[
  2q_3\equiv -s-2bq_2\pmod{b^2}.
\]
It is a unit modulo $b^2$. The following stars have integral central weights, by parity and the defining congruence. Their data are
\begin{align*}
 Y_A&=M\left(-\frac{s+b^2+2bq_2+2q_3}{2b^2}\,;\,\frac12,\frac{q_2}b,\frac{q_3}{b^2}\right),&
 (P,d)&=(2b^2,s),\\
 Y_B&=M\left(-\frac{s+3}2\,;\,\frac12,\frac1b,\frac{b-1}b\right),&
 (P,d)&=(2b,bs).
\end{align*}
Both have $m=2b^2s$. Let $H$ be the odd vectors over $B$ on which $W_2$ acts by $-1$. Use the coordinates
\[
 r\longmapsto (r\bmod4,t=r\bmod b^2,z=r\bmod s).
\]
The Chinese remainder theorem identifies $H$ with functions $f(t,z)=f(-t,-z)$ via restriction to $r\equiv1\bmod4$. The values at $3\bmod4$ are the negatives, and those at even residues vanish. For $C$ the even functions on $\Z/s$, put
\begin{equation}\label{maps}
 \lambda:H\to C,\quad \lambda f(z)=\sum_{j\bmod b}f(bj,z),
 \qquad
 \iota:C\to H,\quad \iota g(t,z)=[b\mid t]g(z).
\end{equation}
For any field $K$ over $B$ we use $H_K=H\otimes_B K$. The map $\lambda$ is onto by using $t=0$, and $\lambda\iota=bI$. Write $\Lambda_Y=\im_B(\odd D^t)$ and $c=(s+1)/2$.

\begin{theorem}[Integral spans]\label{family}
At level $2b^2s$ the two lattices are
\begin{equation}\label{lattices}
 \begin{aligned}
 \Lambda_{Y_A}&=\ker\lambda\subset H,&
 \rk\Lambda_{Y_A}&=s(b^2-1)/2,\\
 \Lambda_{Y_B}&=H,&
 \rk\Lambda_{Y_B}&=(b^2s+1)/2 .
 \end{aligned}
\end{equation}
Over $\Q$ the first is $(I-E_b)H_{\Q}$ and the second is $H_{\Q}$. Over $B$ both lattices are direct summands of the ambient module and
\[
 H/(\Lambda_{Y_A}+\iota C)\simeq (B/bB)^c.
\]
\end{theorem}
\begin{proof}
First the eight-term formula gives the rational images, hence upper bounds on the lattices. We obtain the reverse inclusions by making individual sign patterns survive the coset test.

\subh{The two operators.}
Pair subsets in \eqn{eight} differing at leg one. The pair contributes a factor $I-W_2$ since both other multiplicities are odd. For legs two and three together, the product divided by their lcm is $b$ in both cases. The singletons give $I,\Om(b)$ for $Y_A$ and $I,I$ for $Y_B$. Thus
\begin{equation}\label{twoG}
 \begin{aligned}
 G_A&=(I-W_2)\big((b-1)I-\Om(b)+W_{b^2}\big),\\
 G_B&=(I-W_2)\big((b-2)I+\Om(b)\big).
 \end{aligned}
\end{equation}
On $H$, $W_{b^2}$ reverses $t$ alone, while $L=\Om(b)=\iota\lambda$ by \eqn{old}. Split $H$ by the sign under $t\mapsto-t$. The even part $H^+$ is even in each variable and the odd part $H^-$ is odd in each. The latter is killed by $\lambda$. Thus the restrictions are
\begin{equation}\label{blocks}
 \begin{array}{c|cc}
     &H^+&H^-\\\midrule
  G_A/2& bI-L &(b-2)I\\
  G_B/2& (b-2)I+L &(b-2)I .
 \end{array}
\end{equation}
Since $L^2=bL$ and the $L=b$ space lies in $H^+$, the rational assertions follow from \thm{main}. They place every projected row in $H$, and for $Y_A$ in $\ker\lambda$, since these conditions are linear equations over $B$.

\subh{How a label contributes.}
Let $e_{t,z}$ be a point mass on the two odd-modulus coordinates and write
\[
  u_{t,z}=(e_{t,z}+e_{-t,-z})/2.
\]
Take $A_1=1$, all initial signs positive and $k$ arbitrary. Choose the resulting label $\beta$ in \eqn{rows}. In \eqn{legs} a flip of the first sign alone uses $h$ odd and divisible by the lcm of the last two multiplicities. It fixes $(t,z)$ and interchanges $1,3\bmod4$ in $R$ since $d$ is odd. With the first sign fixed, $h$ is even, so the first coordinate modulo four stays fixed. All flips preserve $z$. Each allowed pattern on legs two and three therefore contributes, after pairing the first signs and projecting, exactly
\[
  \pm\epsilon_2\epsilon_3\,u_{t',z}
\]
in the coordinates of $H$, with one common overall sign depending on the initial $R\bmod4$. Indeed each allowed pattern fixes $h\bmod P$ and hence $k'\bmod d$. The odd projection averages the values at $(t',z)$ and $(-t',-z)$ because of the opposite first-sign coefficients. If $\delta_i=-A_i$ on a flipped leg and $0$ otherwise, the only compatibility condition is
\begin{equation}\label{compat}
    q_2^{-1}\delta_2\equiv q_3^{-1}\delta_3\pmod b,
\end{equation}
using the numerators of the star in question. Here $b$ is the common modulus of the last two legs in \eqn{legs}. The first leg is coprime to both.

\subh{Generators for $Y_A$.}
Here $t=2bA_2+2A_3\bmod b^2$ and $k\bmod s$ independently sets $z$, with step $4b^2$. If $b\nmid t$, choose $A_2\bmod b$ outside $\{0,q_2q_3^{-1}t/2\}$ and take $A_3=t/2-bA_2\bmod b^2$. Neither single flip nor the double flip satisfies \eqn{compat}. We obtain $u_{t,z}$.

For $t=bu$ with $u\ne0\bmod b$, take $A_2=u/4\bmod b$ and $A_3=bu/4\bmod b^2$. Only the third sign can change. Its flip gives $h=-A_3q_3^{-1}\bmod b^2$ and
\[
 t'=t-2sh\equiv t-4A_3=0\bmod b^2
\]
since $2q_3\equiv-s\bmod b$ and $b\mid A_3$. Thus we obtain $u_{bu,z}-u_{0,z}$. Unfolding the simultaneous sign symmetry, a function of sum zero on the multiples of $b$ is generated there by differences with the point at zero. Averaging this elementary basis under simultaneous negation proves generation of $\ker\lambda$ without dividing by $b$.

\subh{Generators for $Y_B$.}
Now $t=2b(2k+1)+2(A_2+A_3)\bmod b^2$. Once $t\bmod b$ is prescribed, varying $k\bmod bs$ gives every lift of $t$ and every $z$ independently, since the step is $4b$ and $(b,s)=1$. For $b\nmid t$ choose two nonzero residues $A_2,A_3\bmod b$ summing to $t/2$. Their opposite numerators in \eqn{compat} forbid all flips of these two legs, giving $u_{t,z}$.

For $t=bu$, take $A_2\ne0\bmod b$ and $A_3=-A_2\bmod b$. Only a simultaneous flip is allowed besides the original choice. It has $h\equiv-A_2\bmod b$ and contributes with a plus sign. The row is, up to sign,
\[
   u_{bu,z}+u_{bv,z},\qquad v=u+2sA_2\bmod b.
\]
As $2s$ is a unit, we have every pair $u\ne v$. On any three distinct indices, adding two pair sums and subtracting the third isolates twice one point mass after averaging. This works even if two averaged masses coincide. All choices of the $A_i$ admit positive representatives in the box of \eqn{rows}.

Finally, $H$ is a direct summand by the two commuting sign projections. Counting the orbits of simultaneous negation gives its rank. The section of $\lambda$ supported on $t=0$ gives the splitting for $\ker\lambda$ and the rank difference $c$. Applying $\lambda$ to the quotient identifies it with $C/bC$.
\end{proof}

\parthead{sec:smith}{What the Gram matrix loses modulo a prime}
\begin{corollary}\label{smith}
Put $h_b=(b^2+1)/2$ and $\rho=(b^2-1)(s-1)/4$. Over $B$, the odd Gram operators $G_A/2,G_B/2$ restricted to $H$ admit the following diagonal forms under invertible row and column operations. Take $c$ copies of the displayed list, then append $\rho$ entries $b-2$ in either case. The lists are
\[
 \begin{array}{c|ccc}
 &\text{one entry}&h_b-2\text{ entries}&\text{one entry}\\\midrule
 Y_A &1&b&0\\
 Y_B &1&b-2&(2b-2)(b-2)
 \end{array}
\]
For every prime $\ell\mid b$, the rank of $\odd G_A$ modulo $\ell$ is $c+\rho$, whereas the projected defect rank is $s(b^2-1)/2$. For $Y_B$ both ranks equal $(b^2s+1)/2$.
\end{corollary}
\begin{proof}
On $H^-$ the assertion is \eqn{blocks}. On $H^+$ take one orbit of $z$ under negation at a time. In the even functions of $t$, use $v=e_0$ and $w=[b\mid t]-bv$. The sum functional on multiples of $b$ has value one on $v$ and zero on $w$. The vector $w$ extends to a basis of its kernel since its coordinate at $t=b$ is one. On $(v,w)$ the two matrices are
\[
 \begin{pmatrix}0&0\\-1&b\end{pmatrix},\qquad
 \begin{pmatrix}2b-2&0\\1&b-2\end{pmatrix}.
\]
Both have a unit entry. Clearing its row and column gives the indicated outer factors, and $L$ vanishes on the remaining kernel vectors. The odd complement of $H$ is killed by $I-W_2$. Reduction preserves the defect ranks by the splittings in \thm{family}.
\end{proof}
For instance $s=1$, $b=9$ gives rank one in place of forty modulo three for $Y_A$. More generally taking $s=1$ and $b=\ell^j$ shows unbounded loss at each fixed odd prime. The loss is in passing from the rows to their Gram matrix.

\head{sec:tests}{A missing line and a partially old space}
\parthead{sec:eighteen}{Two witnesses at level 18}
Take $b=3,s=1,q_2=1$. Then $Y_A=Y_1$, $Y_B=Y_2$. Here $H$ is the odd sign space fixed by $W_9$, the full $18+9$ space. Its only nontrivial old projector is $E_3$, with image on $H$ the lift of the one-dimensional odd space at level two. Thus \thm{family} gives dimension four for $Y_1$ and five for $Y_2$. The first two entries of \cite[Table~2]{cheng} both specify the primitive space. The first is correct for normalized end defects, while the second misses \eqn{extra}. The individual four-component example for $Y_1$ in \cite[\S5.2]{cheng} is unaffected.

To see the line in $Y_2$, choose the label $\beta_0=(\deg(v)-2)_v$ of \cite[(5.1)]{cheng}. Test against $\beta_0+\nu$ in \eqn{legs}. The central reference index is $1$ and the three end indices are $A_i-2$, so set
\[
 z_i=(\epsilon_i A_i-A_i+2)/2,\qquad
 q_i h\equiv z_i\bmod p_i,\qquad
 k\equiv-eh-\sum_i z_i/p_i\bmod d .
\]
Here $P=6$ and $d=3$. The last two congruences on $h$ agree exactly for opposite signs on legs two and three. The table lists all the possibilities.
\begin{center}
\begin{tabular}{ccrcrrcrr}
 \toprule
 &&&&\multicolumn{2}{c}{$A=(1,2,2)$}&&\multicolumn{2}{c}{$A=(3,2,2)$}\\
 \cmidrule{5-6}\cmidrule{8-9}
 $\epsilon$&$\prod_i\epsilon_i$&$h$&&$k$&$R\bmod36$&&$k$&$R\bmod36$\\
 \midrule
 $++-$&$-1$&1&&2&33&&2&3\\
 $+-+$&$-1$&5&&0&9&&0&15\\
 $-+-$&$+1$&4&&1&15&&2&21\\
 $--+$&$+1$&2&&2&27&&0&33\\
 \bottomrule
\end{tabular}
\end{center}
Writing $F_r=F_{18,r}$, the rows give $F_3+F_{15}-2F_9$ and $-2(F_3+F_{15})$. Half the first minus one quarter of the second gives \eqn{extra}. This witness uses simultaneous insertions at several ends.

\parthead{selective}{Removing old vectors at only some divisors}
\begin{corollary}\label{partial}
If $s$ is divisible by a nontrivial square, the normalized space of $Y_A$ equals neither a full sign space nor its primitive part as in \cite[(2.42), (2.44)]{cheng}, for any subgroup or level.
\end{corollary}
\begin{proof}
First work at level $m$. The space $H_{\C}$ is the odd space fixed by $W_{b^2s}$, hence corresponds to $K=\{1,b^2s\}$. By \thm{family}, $E_b$ cuts its dimension by $c$. If $\ell^2\mid s$ for a prime $\ell$, the space left over still contains
\[
   (I-E_b)E_\ell H_{\C},\qquad
   \dim (I-E_b)E_\ell H_{\C}=\frac{s(b^2-1)}{2\ell^2}>0 .
\]
Indeed $E_b E_\ell=E_{b\ell}$ and the lifts in \eqn{old} preserve the $W_2$ sign at both lower levels. This space is orthogonal to the primitive part.

There is no freedom to choose another subgroup. On the orbit of the unit residue $1$, every $E_f$ with $f>1$ vanishes. The action of $\mathcal A$ there is free since $W_a$ fixing $1$ requires $2a\mid 2$. The sign projector is $\odd |K|^{-1}\sum_{a\in K}W_a$. In its row at $1$ the positive entries identify $K$ and the negative entries identify $m*K$. Removing any old subspaces as above leaves that row unchanged. Orthogonal projectors are determined by their images, so equality forces precisely the displayed $K$. The same unit row is nonzero for any nonzero candidate at another level. The progression argument in \scn{sec:rigidity} below therefore forces equality of the levels.
\end{proof}

For $b=3,s=25,q_2=1$ the star is $M(-3;1/2,1/3,7/9)$ and $m=450$. The dimensions of $H_{\C},E_3H_{\C},E_5H_{\C},E_{15}H_{\C}$ are respectively $113,13,5,1$. Thus the normalized rank is $113-13=100$ and the primitive rank is $113-13-5+1=96$.
\begin{figure}[htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (2.0,1.22) {$\ker E_3$};
\node at (6.2,1.22) {$\im E_3$};
\node[anchor=east] at (-.2,.46) {$\ker E_5$};
\node[anchor=east] at (-.2,-.54) {$\im E_5$};
\foreach \x/\y/\n/\lab/\shade in {0/0/96/primitive/ink,4.2/0/12/level 50/soft,0/-1/4/level 18/sea,4.2/-1/1/level 2/soft}{
\fill[\shade,rounded corners=3pt] (\x,\y) rectangle ++(4,.91);
\ifdim\x pt=0pt\def\fg{white}\else\def\fg{ink}\fi
\node[text=\fg] at (\x+2,\y+.455) {\textbf{\n}\quad\lab};}
\end{tikzpicture}
\caption{Joint decomposition of $H_{\C}$ at level $450$ by the two commuting averages. Cells give dimensions and levels of origin. The left column is the defect space by \thm{family}. Its four-dimensional lower cell survives from level $18$.}\label{fig:cells}
\end{figure}

The exact equality tested here is stronger than the one-way comparison of spans in \cite[(2.46)]{cheng}. In fact containment in the full sign space $H_{\C}$ holds for this entire family after normalization. A different issue arises for the raw span.

\head{sec:rigidity}{Why the order of normalization matters}
A simple rigidity argument separates equality of normalized spaces from a statement about one shift for each linear combination. Suppose all sufficiently late terms of the progression $n=n_0+2mj>0$ satisfy
\begin{equation}\label{rigid}
 n^2/(4m)=\Delta+l_j^2/(4m'),\qquad l_j\in\Z_{>0}.
\end{equation}
Then $l_j=\sqrt{(m'/m)n^2-4m'\Delta}$. Its successive differences tend to $2m\sqrt{m'/m}$. These differences are integers, hence eventually constant. Squaring the resulting affine function of $j$ and comparing coefficients forces $\Delta=0$. If $n_0=1$, its intercept also forces $\sqrt{m'/m}$ to be an integer. In particular two normalized spaces each meeting label one can agree only at the same level, since the argument in both directions makes the ratio of square roots and its reciprocal integers.

\begin{proposition}[Raw spans]\label{raw}
Whenever $\mathcal V(Y)\ne0$, the unnormalized integrals in \eqn{integral} span an infinite-dimensional space, even modulo finite terms. Some sum of two such integrals cannot agree, up to one scalar, one shift and a finite correction, with any linear combination of false theta functions at one level.
\end{proposition}
\begin{proof}
Choose a nonzero row after odd projection. Replace $A_1$ by $A_1+2p_1 j$ for $j\ge0$, carrying its label along by \scn{sec:coset}. After normalization the row is unchanged. Before normalization the additional shift is
\[
 \Delta_j=(L_1^{-1})_{t_1t_1}\,p_1 j(A_1+p_1j).
\]
These integers are strictly increasing. Two distinct shifts have only finitely many coinciding exponents, because a fixed nonzero difference of integer squares has finitely many factorizations. This proves independence. In a sum of two terms, a surviving progression from each would force the same proposed shift to equal two different numbers by \eqn{rigid}.
\end{proof}

In \cite[(2.46)--(2.48), Conjecture 4(1)]{cheng} the comparison is one-way, for every element of the first span. Even that direction fails for the raw sum above. The literal equality in Conjecture $4'(1)$ there also fails, since finitely many Jacobi components cannot span the infinite-dimensional raw space. For an explicit example take $Y_1$, $\beta_0=\deg-2$ at each vertex and $A=(1,1,1)$. Equation \eqn{legs} gives the residues $35,19,17,1$ with signs $+,+,-,-$, hence $-2(F_{18,1}+F_{18,17})$. At $(5,1,1)$ the same test gives the same row for $\beta_0$, and the shift increases by $(25-1)/8=3$.

This distinction is compatible with the individual defect formula for Brieskorn spheres in \cite[Theorem 1]{cheng}. For pairwise coprime $p_i$ and $d=1$, all $w_J=1$ and \eqn{eight} factors as $\prod_i(I-W_{p_i})$. Its image has sign $-1$ on each leg, equivalently sign $+1$ on all pair products and odd total sign. This recovers exactly the indicated Brieskorn space after individual normalization.

\head{sec:consequences}{Quantum Jacobi forms and mock lifts}
The same projector $\Pi$ from \thm{sectors} has two analytic uses. It selects a strong quantum modular form on the negative side. It also tests the poles of any ordinary harmonic Maass lift with the projected shadow. The second test does not identify a topological invariant of the opposite orientation.

\parthead{sec:quantum}{The normalized Jacobi statement}
Let $\rho_m$ denote the Weil representation on the theta vector, with $S$-matrix $e^{-\pi i/4}\mathcal S$ and $T$-matrix as in \scn{sec:count}. Put
\[
  \theta_{m,r}(\tau,z)=\sum_{n\equiv r\,(2m)}q^{n^2/(4m)}e^{2\pi i n z},
  \qquad g_r=(2\pi i)^{-1}\partial_z\theta_{m,r}(\tau,0).
\]
Write $F=(F_{m,r})_r$, $g=(g_r)_r$. By Poisson summation on the progressions,
$\theta_m(-1/u,z/u)=\sqrt{-iu}\,e^{2\pi i m z^2/u}\mathcal S\theta_m(u,z)$.
Differentiating gives $g(-1/u)=u\sqrt{-iu}\,\mathcal Sg(u)$. Translation acts on $g$ by $\rho_m(T)$. The absence of a constant term thus gives exponential decay up to a power at every rational cusp, along non-tangential paths.

\begin{proposition}\label{qjac}
The vector $\Pi F$ is a strong quantum modular form of weight $1/2$ with the theta multiplier in the boundary convention below. In the sense of \cite[Definition 5, p.~22]{cheng},
\[
  \sum_{r\bmod 2m}\overline{(\Pi F)_r(\tau)}\,\theta_{m,r}(\tau,z)
\]
is a skew-holomorphic quantum Jacobi form of weight one and index $m$. Its coefficients before conjugation span exactly $\mathcal V(Y)$ modulo finite terms.
\end{proposition}
\begin{proof}
We give the vector version of the Eichler integral argument of Bringmann and Rolen \cite[Theorem 1.1, Proposition 2.1 and \S2.2]{br}, keeping the square root explicit. With $K=1/(i\sqrt{2m})$ and principal roots,
\[
 F(\tau)=K\int_{\tau}^{i\infty}\frac{g(u)}{\sqrt{-i(u-\tau)}}\,du.
\]
Indeed $\int_0^\infty e^{-2\pi Nt}t^{-1/2}\,dt=1/\sqrt{2N}$ and $N=n^2/(4m)$. At $x\in\Q$ the radial value is given by the integral starting at $x$. For $x\ne0$, substituting $z=-1/u$ in the integral from $-1/x$ gives
\begin{equation}\label{period}
 F(x)-\frac{\mathcal S^{-1} F(-1/x)}{\sgn(x)\sqrt{-ix}}
    =K\int_0^{i\infty}\frac{g(u)}{\sqrt{-i(u-x)}}\,du .
\end{equation}
The ratio of the two kernels including the derivative and the weight squares to $-ix$ and tends to $\sgn(x)\sqrt{-ix}$ as $u\to x+i0$. This is $e^{-\pi i/4}\sqrt{x-i0}$. The transformed path ends at zero. Cusp decay permits the deformation, and the period on the right is real analytic off zero. Translation has zero period.

The same calculation holds to every order. The formal expansion at $x$ in $w=\tau-x$ is
\[
 K\sum_{j\ge0}\frac{\binom{2j}{j}w^j}{4^j}
  \int_x^{i\infty}\frac{g(u)\,du}{(u-x)^j\sqrt{-i(u-x)}} .
\]
For $w=iv$, $v\downarrow0$, the segment of height at most $2v$ is exponentially small, including the integrable endpoint singularity. Above $2v$ the binomial remainder after degree $N$ is bounded by a constant times $|w/(u-x)|^{N+1}$ relative to the unexpanded kernel at $x$. The required integrals converge by cusp decay. In the expansion at $-1/x$ substitute $-1/(x+w)+1/x$ for the increment. The same change of variables, coefficient by coefficient, gives the Taylor expansion of \eqn{period} with $\sqrt{-ix}$ replaced by $\sqrt{-i(x+w)}$ and the sign held fixed. This proves the strong transformation laws on the generators. Projection preserves them since $\Pi$ commutes with both. Its rows span its image since it is real symmetric, so \thm{main} gives the claimed span.
\end{proof}

\parthead{sec:poles}{The projected shadow forces poles}
Consider ordinary harmonic weak Maass forms $X$ of weight $1/2$ for the dual $\overline{\rho_m}$ on the full metaplectic group, with cuspidal shadow
$\xi_{1/2}X=2iy^{1/2}\overline{\partial_{\bar\tau}X}$, $y=\Im\tau$.
We ask for
\begin{equation}\label{lift}
  \Pi X=X,\qquad \xi_{1/2}X=\Pi g/\sqrt m.
\end{equation}
The scale is that of Li and Schwagenscheidt \cite[(1.1), Theorem 1.1(1)]{li}. Such a lift exists by applying $\Pi$ to theirs, since $\Pi$ is real and hence commutes with the dual action as well. A lift is a candidate at the level of modular transformations. Even two constructions satisfying a modular and resurgent characterization can give different series \cite[Theorem 1 and p.~16]{jag}.

\begin{theorem}[Polar test]\label{polar}
Let $X_{\rm pol}=\sum_{N>0}a(-N)q^{-N}$ be a finite vector polynomial with $\Pi X_{\rm pol}=X_{\rm pol}$ and $a_r(-N)=0$ unless $N\equiv r^2/(4m)\bmod1$. There is a lift \eqn{lift} with negative-power part $X_{\rm pol}$ if and only if
\begin{equation}\label{test}
  \sum_{N>0} b(N)^t a(-N) = (h,\Pi g/\sqrt m)_{\rm Pet}
 \qquad\text{for all }h=\sum_{N>0}b(N)q^N\in\Pi S_{3/2}(\rho_m).
\end{equation}
Here the Petersson product is linear in the first variable, with the unscaled fundamental-domain integral. Such a lift is unique. If $f^2\mid m$ and $E_f\Pi\ne0$, some $j>0$ divisible by $f$ must satisfy
\begin{equation}\label{pole}
  E_f a(-j^2/(4m))\ne0.
\end{equation}
In particular the pole order is at least $f^2/(4m)$.
\end{theorem}
\begin{proof}
The coefficient pairing of Bruinier and Funke \cite[Proposition 3.5, (3.10)]{bf} gives \eqn{test}. The constant term drops out for cusp forms. Conversely their Proposition 3.11 provides a harmonic form with cuspidal shadow and prescribed negative part, allowing a constant term. Use the discriminant form of $\langle-2m\rangle$ and the compatible odd symmetry already imposed by $\Pi$. Projecting preserves $X_{\rm pol}$. Now \eqn{test} identifies the shadow by nondegeneracy on the projected cusp space, since both shadows lie there. This is a finite linear test on a basis.

The difference $U$ of two lifts with the same $X_{\rm pol}$ is holomorphic, because its shadow vanishes and it has no polar terms. Pairing $U$ with $\theta_m$ gives a holomorphic Jacobi form of weight one, index $m$ and level one. Indeed the dual multipliers cancel and the nonnegative exponents of $U$ give nonnegative Jacobi discriminants. Skoruppa's vanishing theorem $J_{1,m}(1)=0$ \cite[Satz 6.1]{sko85} forces this Jacobi form to vanish. See also \cite[p.~18, before Theorem 10]{sko07} and \cite[p.~4, after (1.6)]{cdh}. The disjoint residue classes of the elliptic Fourier modes then give $U=0$.

Finally take $h=E_f\Pi g$. For $j>0$ its coefficient at $j^2/(4m)$ is $j E_f\Pi(e_j-e_{-j})$, with indices reduced modulo $2m$. These differences span the odd space, so $h\ne0$. All its nonzero coefficients have $f\mid j$ since $E_f$ commutes with $\Pi$ and vanishes on indices not divisible by $f$. The right side of \eqn{test} is $\|h\|^2/\sqrt m>0$. Each coefficient belongs to $\im E_f$, proving \eqn{pole} by symmetry of $E_f$.
\end{proof}

For $Y_2$ at level $18$, $E_3\Pi\ne0$. Every lift \eqn{lift} must have a pole of order at least $1/8$ in that old direction. A pole confined to $q^{-1/72}$ cannot suffice. For $Y_1$, $E_3\Pi=0$ and this particular obstruction disappears. At level $450$ the four-dimensional cell in \fig{fig:cells} forces a pole of order at least $1/72$ by $f=5$. These tests use no proposed positive surgery formula. They neither prescribe the topological polar data nor cover general mixed mock completions.

\end{document}